\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,top=25mm,bottom=25mm,left=27mm,right=27mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154E61}
\usepackage[unicode,bookmarksopen=false,hypertexnames=false]{hyperref}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,pdfauthor={Zhennuo Xiang},
pdftitle={Contractions on stable almost transitive spaces}}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\K}{\mathcal K}

\newcommand{\ind}{\mathrm{ess}}

\newcommand{\AP}{\mathcal P}
\newcommand{\Iso}{\operatorname{Iso}}

\newcommand{\st}{\mathbin{\star}}
\newcommand{\dil}{\mathbin{\odot}}
\newcommand{\nm}[1]{\left\lVert #1\right\rVert}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\title[Contractions on stable almost transitive spaces]{Contractions on stable almost transitive Banach spaces}
\author{Zhennuo Xiang}
\address{Central University of Finance and Economics}
\email{zhennuoxiang@gmail.com}
\date{}
\begin{document}
\begin{abstract}
Let $X$ be an infinite-dimensional real Banach space with a stable almost transitive norm. If $X$ is not linearly isometric to a Hilbert space, there is a constant $c_X>0$ such that $\|I-T\|_{\mathrm{ess}}\ge c_X\|I-T\|$ for every linear contraction $T$ on $X$. Consequently, a contractive projection onto a proper subspace of finite codimension forces the given norm to come from an inner product. The proof gives an exponent $1\le p<\infty$ and a single net of surjective isometries $g$ along which $\|x+gy\|^p$ tends to $\|x\|^p+\|y\|^p$ for every $x,y\in X$. We use this simultaneous approximation to transfer a three-point centering inequality to compact perturbations of the identity.
\end{abstract}
\maketitle
\allowdisplaybreaks[1]
\interfootnotelinepenalty=10000
\clubpenalty=9500
\widowpenalty=9500
\displaywidowpenalty=9500
\raggedbottom
\setlength{\emergencystretch}{2em}

\section{Introduction}

Let $X$ be a real Banach space, $S_X$ its unit sphere and $G=\Iso(X)$ its group of surjective linear isometries. The norm is \emph{almost transitive} if $Gx$ is dense in $S_X$ for every $x\in S_X$. It is \emph{stable} if, for any two bounded sequences $(x_i)$ and $(y_j)$ in $X$,
\[
 \lim_i\lim_j\|x_i+y_j\|=\lim_j\lim_i\|x_i+y_j\|
\]
whenever both iterated limits exist. We use the given norm throughout. Write $\K(X)$ for the compact linear operators on $X$ and $\|A\|_{\ind}=\inf_{K\in\K(X)}\|A-K\|$.

Mazur's rotations problem asks whether a separable real Banach space with a transitive norm must be isometric to a Hilbert space. One way to approach this problem is to ask how much local symmetry the norm must admit in addition to the density of each orbit. Randrianantoanina \cite[Theorem 2.7]{Ra} proved the Hilbert space conclusion for almost transitive spaces of dimension at least three admitting a norm-one projection onto a hyperplane. Cabello S\'anchez asked whether the conclusion persists for a $1$-complemented subspace of finite codimension greater than one \cite[Problem 5.5]{CFR}.

The adjacent problem in \cite[Problem 5.4]{CFR} assumes an isometry whose difference from the identity has nonzero finite rank. Tanaka \cite{Ta} treats that problem under convex transitivity. For a contractive projection $P$, the identity $P^2=P$ gives an involution $2P-I$, but its norm can exceed one. Our hypothesis on the local operator is weaker still. We allow any contraction whose difference from the identity is compact and nonzero. We impose stability on the norm.

\begin{thm}\label{main}
Suppose $X$ is infinite dimensional and its norm is stable and almost transitive. If the norm is not induced by an inner product, there is $c_X>0$ such that
\begin{equation}\label{bound}
       \|I-T\|_{\ind}\ge c_X\|I-T\|\qquad(\|T\|\le1).
\end{equation}
\end{thm}

\begin{cor}\label{proj}
Under the hypotheses of dimension, stability and almost transitivity in Theorem~\ref{main}, the existence of a contraction $T\ne I$ with $I-T$ compact implies that $X$ is linearly isometric to a Hilbert space. In particular this holds if $X$ admits a contractive projection onto a proper subspace of finite codimension.
\end{cor}
\begin{proof}
The first assertion follows from \eqref{bound}. For the second, $\ker(I-P)=P(X)$, so $I-P$ has finite rank and is nonzero.
\end{proof}

The proof starts with a simultaneous form of asymptotic separation.
\begin{thm}\label{sep}
Let $X$ be infinite dimensional, stable and almost transitive. There are $1\le p<\infty$ and an ultrafilter $q$ on $G$ such that
\begin{equation}\label{sepeq}
      \lim_{g\to q}\|x+gy\|^p=\|x\|^p+\|y\|^p
                        \qquad(x,y\in X).
\end{equation}
\end{thm}
The ultrafilter gives a net by choosing a point in each of its sets, ordered by reverse inclusion. Thus one may simultaneously impose any finite list of tests in \eqref{sepeq}. The argument makes no separability assumption.

Krivine and Maurey \cite{KM} introduced stability and developed the calculus of types that we use. We combine it with minimal idempotents of the space of ultrafilters on a discrete group \cite{HS}. The compact part of the resulting action is related to weakly almost periodic dynamics \cite{EN}. We prove the required uniformity directly by constructing a forbidden triangular array. A counting argument then shows that the radius of a convolution of unit types in this part depends only on the number of factors.

The second ingredient concerns the increase in norm caused by subtracting a mean. For scalar $L_p$ spaces the relation between centering, compact operators and projections has been studied by Shargorodsky and Sharia \cite{SS1,SS2}. We use equal masses at three points of $X$. A strict increase produces three centered vectors that all become shorter under the same translation. After copying the triple by \eqref{sepeq}, we rotate a fixed translation vector and select one entry in each copy so that a prescribed compact operator has small output. Averaging the powers of a contraction gives the linear lower bound \eqref{bound}.

\section{Types and the action of the isometries}\label{types}

\subsection*{Double limits}
For $x\in X$ put $d_x(z)=\|z+x\|$. A \emph{type} is a pointwise ultralimit $\alpha=\lim_{i\to u}d_{x_i}$ of a bounded family. Its radius is $|\alpha|=\alpha(0)$. We may take the representing ultrafilter on $X$ itself, by taking the image of $u$ under $i\mapsto x_i$. Eventual boundedness suffices throughout, since values off a member of the ultrafilter can be changed. Each type is nonnegative, $1$-Lipschitz and satisfies
\[
  \big|\alpha(z)-\|z\|\big|\le |\alpha|.
\]
In particular $d_0$ is the only type of radius zero.

\begin{lem}\label{double}
In a stable space the two ultralimits of $\|x_i+y_j\|$ commute for arbitrary bounded families and arbitrary ultrafilters on their index sets.
\end{lem}
\begin{proof}
Write $a_i=\lim_{j\to v}\|x_i+y_j\|$, $b_j=\lim_{i\to u}\|x_i+y_j\|$, $r=\lim_{i\to u}a_i$ and $s=\lim_{j\to v}b_j$. At stage $k\ge1$ choose indices $i_k,j_k$ such that
\[
 |a_{i_k}-r|,\ |b_{j_k}-s|<1/k,\qquad
 \big|\|x_{i_l}+y_{j_k}\|-a_{i_l}\big|,\
 \big|\|x_{i_k}+y_{j_l}\|-b_{j_l}\big|<1/k\quad(l<k).
\]
Each index is subject to finitely many conditions belonging to its own ultrafilter. The selected sequences have ordinary iterated limits $r,s$. Stability gives $r=s$.
\end{proof}

For ultrafilters $u$ and $v_i$ the iterated ultrafilter on pairs is defined by declaring a property to hold for almost all pairs if it holds for $u$-almost all $i$ and then for $v_i$-almost all $j$. Its limit of any bounded real array is the corresponding iterated limit, by the triangle inequality. This construction also shows that a pointwise ultralimit of types of bounded radii is a type. Indeed, take representing families with norms at most one more than their radii, and use the iterated ultrafilter.

For types $\alpha,\beta$ represented by $(x_i,u),(y_j,v)$ define
\[
 (\alpha\st\beta)(z)=\lim_{i\to u}\lim_{j\to v}\|z+x_i+y_j\|,
 \qquad C(\alpha,\beta)=|\alpha\st\beta|.
\]
The inner limit gives $\beta(z+x_i)$. Interchanging the limits by Lemma~\ref{double} proves independence of both representations and commutativity. Iterating three times proves associativity. The identity is $d_0$ and $C(\alpha,d_z)=\alpha(z)$. We have
\[
 |\alpha\st\beta|\le|\alpha|+|\beta|.
\]
If $\alpha_i\to\alpha$ pointwise along an ultrafilter and the radii are bounded, then $C(\alpha_i,\beta)\to C(\alpha,\beta)$. To see this, represent $\alpha$ by the iterated ultrafilter just described and take the limit defining $\beta$ last. The same assertion for $\alpha_i\st\beta$ at $z$ follows by replacing $\beta$ with $\beta\st d_z$. We shall only use separate continuity here.

For $t\in\R$ write $t\dil\alpha$ for the type represented by $t x_i$. For $t\ne0$ it equals $|t|\alpha(z/t)$ at $z$, and $0\dil\alpha=d_0$. Dilation distributes over convolution and multiplies the radius by $|t|$. An isometry acts by $(g\alpha)(z)=\alpha(g^{-1}z)$, preserving the radius, dilation and convolution. For an ultrafilter $u$ on $G$ put $u\alpha=\lim_{g\to u}g\alpha$ pointwise. Write $\check u$ for the image of $u$ under inversion. The pointwise limit preserves the radius and dilation. By separate continuity,
\begin{equation}\label{adj}
            C(u\alpha,\beta)=C(\alpha,\check u\beta).
\end{equation}
Preservation of convolution requires a further argument.

\subsection*{Minimal idempotents}
Endow $G$ with the discrete topology. In the compact Hausdorff space $\beta G$ of its ultrafilters the sets $\{u:E\in u\}$, $E\subset G$, form a clopen base. Compactness follows, for example, by extending a family of sets with the finite intersection property to an ultrafilter. Define $uv$ by taking the iterated limit of $gh$ with $g\to u$ outside and $h\to v$ inside. This gives an associative product with $(uv)\alpha=u(v\alpha)$. For fixed $v$ the map $u\mapsto uv$ is continuous, by the definition on basic clopen sets.

Choose a minimal nonempty closed left ideal $L$ by compactness and Zorn's lemma. It contains an idempotent $q$. Indeed, a minimal nonempty compact subsemigroup $D$ of $L$ exists by the same argument. For $a\in D$, $Da$ is a nonempty compact subsemigroup of $D$, so $Da=D$. Now $\{b\in D:ba=a\}$ is also a nonempty compact subsemigroup and hence equals $D$. In particular $a^2=a$. For every $u\in\beta G$, $(\beta G)u q$ is a nonempty compact left ideal contained in $L$, so
\begin{equation}\label{ret}
       q^2=q,\qquad \forall u\in\beta G\quad\exists v\in\beta G
                      \quad v u q=q.
\end{equation}

\subsection*{Uniformity on bounded tests}
Let $\AP$ be the set of types $\alpha$ with the following property. For every $u\in\beta G$ and $R>0$,
\begin{equation}\label{ap}
 \lim_{g\to u}\sup_{|\beta|\le R}
     |C(g\alpha,\beta)-C(u\alpha,\beta)|=0 .
\end{equation}
We use the same symbol for the absolute value of a real number and the radius of a type.

\begin{lem}\label{uniform}
For every type $\xi$, $q\xi\in\AP$.
\end{lem}
\begin{proof}
Put $\alpha=q\xi$ and $\Delta(a,b,c)=|C(a,b)-C(a,c)|$. Suppose \eqref{ap} fails. For some $u\in\beta G$ and $R,\eps>0$ we can choose $\beta_g$ of radius at most $R$ such that
\[
 |C(g\alpha,\beta_g)-C(u\alpha,\beta_g)|>\eps
\]
for $u$-almost all $g$. Put $\beta=\lim_{g\to u}\beta_g$. Both $C(u\alpha,\beta_g)$ and $C(g\alpha,\beta)$ tend to $C(u\alpha,\beta)$. Hence $\Delta(g\alpha,\beta_g,\beta)>\eps/2$ for $u$-almost all $g$.

We construct triples $(k_i,b_i,c_i)$ with $k_i\in G$, $|b_i|,|c_i|\le R$ so that
\begin{align*}
 \Delta(k_i\alpha,b_j,c_j)&<\eps/4 &&(i<j),\\
 \Delta(k_j\alpha,b_i,c_i)&>\eps/2 &&(i\le j).
\end{align*}
Suppose finitely many triples have been chosen. Take $k$ equal to the last $k_i$, or to the identity initially. Then $\Delta(k\alpha,b_i,c_i)>\eps/2$ for all old indices. Choose $v$ as in \eqref{ret}. Since $kv u\alpha=k\alpha$, separate continuity gives an $h\in G$ such that, for $u$-almost all $g$,
\[
               \Delta(khg\alpha,b_i,c_i)>\eps/2
                \quad\text{for all old }i .
\]
For this fixed $h$ the quantities $\Delta(k_i\alpha,kh\beta_g,kh\beta)$ tend to zero along $u$. Choose $g$ satisfying all the preceding strict inequalities, the new diagonal inequality, and these last bounds with threshold $\eps/4$. The new triple is $(khg,kh\beta_g,kh\beta)$. Simultaneous rotation preserves $C$, so its diagonal inequality holds.

Take the two iterated limits of $\Delta(k_i\alpha,b_j,c_j)$ along a free ultrafilter on the positive integers. The bounds give one limit at most $\eps/4$ and the other at least $\eps/2$. Yet both equal $\Delta$ at the three pointwise limiting types, by separate continuity. This contradiction proves the assertion.
\end{proof}

\begin{lem}\label{part}
The set $\AP$ is the image of $q$. It is closed under convolution, real dilation and every action $u\in\beta G$. Moreover
\begin{align}
  u(\alpha\st\beta)&=u\alpha\st u\beta &&(\alpha\in\AP), \label{pres}\\
  C(\alpha,q\beta)&=C(\alpha,\beta) &&(\alpha\in\AP), \label{absorb}\\
  q(u\beta)&=u(q\beta) &&(\beta\ \text{arbitrary}).\label{central}
\end{align}
\end{lem}
\begin{proof}
For fixed $z$ compare $C(g\alpha,g\beta\st d_z)$ with $C(u\alpha,g\beta\st d_z)$. Their difference tends to zero by \eqref{ap}, since the test has radius at most $|\beta|+\|z\|$. Separate continuity identifies the second limit. This proves \eqref{pres}. Also $k\alpha\in\AP$ for $k\in G$, upon taking the image of $u$ under $g\mapsto gk$.

For $\alpha\in\AP$, \eqref{adj} and \eqref{pres} give, for every $\beta$,
\[
 C(\check u(u\alpha),\beta)=C(u\alpha,u\beta)
    =|u(\alpha\st\beta)|=C(\alpha,\beta).
\]
Testing with $d_z$ gives $\check u(u\alpha)=\alpha$. Taking $u=q$, the same argument applies to $q\alpha$ by Lemma~\ref{uniform}. As $q^2=q$, we obtain $\alpha=q\alpha=\check q\alpha$. This proves the image description and \eqref{absorb}. Closure under convolution and dilation follows. Applying \eqref{absorb} twice gives
\[
           C(q\alpha,\beta)=C(q\alpha,q\beta)=C(\alpha,q\beta)
\]
for arbitrary types. For $k\in G$ this implies
\[
 C(q(k\alpha),\beta)=C(\alpha,k^{-1}q\beta)
     =C(q\alpha,k^{-1}q\beta)=C(kq\alpha,\beta),
\]
using $k^{-1}q\beta,kq\alpha\in\AP$. Passing to a limit $k\to u$ in the first and last expressions is justified by the preceding symmetry of $q$ and separate continuity. This proves \eqref{central}, and hence invariance of the image.
\end{proof}

\begin{lem}\label{trans}
Any two types $\alpha,\beta\in\AP$ of radius one satisfy $u\alpha=\beta$ for some $u\in\beta G$. Every $\alpha\in\AP$ satisfies $(-1)\dil\alpha=\alpha$. Consequently for $\alpha\in\AP$, any $\beta$, and $0\le r\le t$,
\begin{equation}\label{mono}
             |\beta\st(r\dil\alpha)|\le|\beta\st(t\dil\alpha)|.
\end{equation}
\end{lem}
\begin{proof}
Fix $e\in S_X$. Each unit type equals $v d_e$ for some $v\in\beta G$. In a representing family the norms tend to one, so normalizing its vectors does not change the type. Approximate each normalized vector within $1/n$ by a rotation of $e$. First take the representing limit, then a free limit in $n$. Thus $\alpha=v d_e$, $\beta=w d_e$. By \eqref{central} we have $\alpha=v(qd_e)$ and $\beta=w(qd_e)$. The inverse calculation in Lemma~\ref{part} gives $w\check v\alpha=\beta$.

Choose a bounded sequence $(x_i)$ with $\|x_i-x_j\|\ge1$ for $i\ne j$, by Riesz's lemma and rescaling. Its free limiting type $\xi$ satisfies $\xi(z)\ge1/2$ for all $z$, since two vectors cannot be in the open ball of radius $1/2$ about $-z$. The same lower bound holds for $\eta=q\xi$. Then $((-1)\dil\eta)\st\eta$ has radius at least $1/2$, belongs to $\AP$, and is fixed by dilation by $-1$. Normalize it to radius one. Transitivity as just proved and the commutation of dilations with $u$ give the symmetry of all unit types in $\AP$, hence of all its elements.

For $t>0$, write $z+rx$ as the convex combination of $z+tx,z-tx$ with coefficients $(t+r)/(2t),(t-r)/(2t)$. Pass to the representing limit for $\alpha$ in $x$ and use symmetry, then take the representing limit for $\beta$ in $z$. The case $t=0$ is immediate.
\end{proof}

\section{The radius of a convolution}\label{radius}

Fix a type $\alpha_0\in\AP$ of radius one. A word $w$ is a finite multiset of unit types in $\AP$. Denote by $|w|$ its length, by $\Sigma w$ its convolution, and by $N(w)=|\Sigma w|$ its radius. The empty convolution is $d_0$. Write $c_n$ for the radius of $n$ copies of $\alpha_0$. By Lemmas~\ref{part} and \ref{trans} this value is the same for $n$ copies of any single unit type in $\AP$. We have $c_0=0$, $c_1=1$, and $1\le N(w)\le |w|$ for nonempty $w$, by \eqref{mono} and the triangle inequality. Concatenation is denoted by $+$.

\begin{lem}\label{pack}
Let $n\ge1$ and $0\le l<c_n<r$. There is an integer $D\ge0$ such that for every word $w$ some word $v$ satisfies
\begin{equation}\label{compressed}
 n|v|\le |w|\le n|v|+D,\qquad
 lN(v)\le N(w)\le rN(v)+D .
\end{equation}
\end{lem}
\begin{proof}
Put $\rho_R(a,b)=\sup_{|\gamma|\le R}|C(a,\gamma)-C(b,\gamma)|$. Unit types in $\AP$ are totally bounded for $\rho_n$. Otherwise there is an $\eps$-separated sequence. Each term can be approximated within $\eps/4$ by $g_i\alpha_0$ in $\rho_n$, by Lemma~\ref{trans} and \eqref{ap}. Along a free ultrafilter on $i$ these rotations converge in $\rho_n$ by \eqref{ap} applied to its image under $i\mapsto g_i$. This contradicts separation.

Cover by $m$ balls of radius $\delta$ centered at unit types, where $n\delta<\min(c_n-l,r-c_n)$. Assign each letter to a ball that contains it. Group the letters in each ball in sets of $n$, leaving at most $D=m(n-1)$ letters in total. Every full group has radius in $[l,r]$. Replacing one letter by the center changes the radius by at most $\delta$, since the convolution of the other $n-1$ letters has radius at most $n-1$. After $n$ replacements the radius is $c_n$.

For each group take as a letter of $v$ its convolution divided by its radius. These radii are at least one. With all other factors held fixed, \eqref{mono} allows each group radius to be replaced by $l$ for a lower bound and $r$ for an upper bound. The leftovers can be dropped for the lower bound and cost at most $D$ for the upper bound. Dilation distributes over convolution, proving \eqref{compressed}.
\end{proof}

\begin{prop}\label{count}
For every word $w$, $N(w)=c_{|w|}$.
\end{prop}
\begin{proof}
Only $n=|w|\ge2$ needs proof. Set $a=N(w)$. For every $k\ge0$ there is a word $w_k$ of length $n^k$ and radius $a^k$. Start with one letter. To replace a letter $\beta$, choose $u$ taking the normalized type of $\Sigma w$ to $\beta$. Applying $u$ to the letters of $w$ gives a word with convolution $a\dil\beta$ by \eqref{pres}. Make this replacement separately for every letter. The radius is multiplied by $a$.

Suppose $a>c_n$. Choose $c_n<r<a$, take $l=0$ in Lemma~\ref{pack}, and set $B=D/(r-1)$. Induction on $k$ gives
\[
             N(z)+B\le(1+B)r^k\qquad (|z|\le n^k).
\]
The case $k=0$ follows from the length bound. At the next step the shorter word $v$ has length at most $n^k$, and $N(z)+B\le r(N(v)+B)$ since $D+B=rB$. Apply the estimate to $w_k$ to contradict $a/r>1$.

If $a<c_n$, take $a<l<c_n<r$. This time induction gives
\[
      N(z)\ge l^k\qquad\text{if}\qquad |z|+D\ge(D+1)n^k.
\]
At $k=0$ the condition means $z$ is nonempty. At the next step
$n(|v|+D)\ge |z|+D$ by \eqref{compressed} and $n\ge2$, so the bound follows from $N(z)\ge lN(v)$. Apply it to $D+1$ copies of $w_k$ concatenated. The triangle inequality gives $l^k\le(D+1)a^k$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sep}]
For any unit types $\alpha,\beta\in\AP$ and any $m,n\ge0$,
\begin{equation}\label{mn}
      |(c_m\dil\alpha)\st(c_n\dil\beta)|=c_{m+n}.
\end{equation}
Indeed, by the replacement argument above, each factor is a convolution of the required length, including length zero. Proposition~\ref{count} applies. Also $c_{n^k}=c_n^k$ for $n\ge1$ by the construction of $w_k$, and $c_n$ is nondecreasing by \eqref{mono}.

We first exclude $c_2=1$. In that case \eqref{mn} at $m=n=1$, scaling and \eqref{mono} give $C(\alpha,\beta)=\max(|\alpha|,|\beta|)$ on $\AP$. Hence by \eqref{absorb},
\begin{equation}\label{max}
         \lim_{g\to q}\|x+gy\|=C(qd_x,qd_y)=\max(\|x\|,\|y\|).
\end{equation}
Let $A=\{x:9/10<\|x\|<11/10\}$. Starting from $x_1=e\in S_X$, choose $y_j=g_j e$ and $x_{j+1}=x_j+y_j$ so that
\[
 x_i\in A,\qquad x_i+y_j\in A\ (i\le j),\qquad
 \|x_i+y_j\|>9/5\ (i>j).
\]
At step $j$ require $x_i+g_j e\in A$ for $i\le j$, $\|x_j+2g_j e\|>9/5$, and $\|x_j+y_i+g_j e\|>9/5$ for $i<j$. All hold on members of $q$ by \eqref{max} and induction. The two free iterated limits of $\|x_i+y_j\|$ are separated, contrary to Lemma~\ref{double}.

Thus $1<c_2\le2$. Put $p=\log 2/\log c_2\ge1$. For $n>1$ and positive integers $i$, set $t=i\log n/\log 2$. Comparing $2^{\lfloor t\rfloor}\le n^i\le2^{\lceil t\rceil}$ and using the power identity gives
\[
   \lfloor t\rfloor\log c_2\le i\log c_n\le\lceil t\rceil\log c_2.
\]
Divide by $i$ and let $i\to\infty$ to obtain $c_n^p=n$, also valid for $n=0,1$. For $t\ge0$, $n\ge1$ and $m=\lfloor nt^p\rfloor$, we have $c_m\le c_n t\le c_{m+1}$. By \eqref{mn} and \eqref{mono}, for unit $\alpha,\beta\in\AP$,
\[
    n+m\le n|\alpha\st(t\dil\beta)|^p\le n+m+1 .
\]
Let $n\to\infty$ and scale. This gives $C(\alpha,\beta)^p=|\alpha|^p+|\beta|^p$ on $\AP$, also when one radius vanishes. Finally
$\lim_{g\to q}\|x+gy\|=C(qd_y,d_x)=C(qd_y,qd_x)$ by \eqref{absorb}. This proves \eqref{sepeq}.
\end{proof}
\section{Centering and compact perturbations}\label{centering}

\subsection*{Three points detect the parallelogram law}

\begin{lem}\label{three}
Let $X\ne\{0\}$ and $p>0$. Suppose that for all $x_1+x_2+x_3=0$ and all $h\in X$,
\begin{equation}\label{cent}
         \sum_{j=1}^3\|x_j\|^p\le \sum_{j=1}^3\|x_j+h\|^p .
\end{equation}
Then $p=2$ and the norm is induced by an inner product.
\end{lem}
\begin{proof}
Use $(e,e,-2e)$ with $\|e\|=1$ and $h=te$. Near $t=0$ the right side is $2(1+t)^p+(2-t)^p$. Its derivative at zero must vanish, giving $p(2-2^{p-1})=0$.

For $p=2$ fix $x,v$ and write $A_j=\|x+jv\|^2+\|-x+jv\|^2$. Apply \eqref{cent} to $x+jv,-x+jv,-2jv$ with shift $v$, and to the triple at $j+1$ with shift $-v$. The squared lengths of the third entries give
\[
           (4j-1)\|v\|^2\le A_{j+1}-A_j\le (4j+5)\|v\|^2 .
\]
Summing over $0\le j<n$ yields $|A_n-2\|x\|^2-2n^2\|v\|^2|\le3n\|v\|^2$. Put $v=y/n$ and let $n\to\infty$. The parallelogram identity follows, and real polarization gives the inner product.
\end{proof}

From now on take $p,q$ from Theorem~\ref{sep}. For each integer $m\ge1$ there is an ultrafilter on $G^m$ such that
\begin{equation}\label{frame}
    \lim_{(g_i)}\nm{x+\sum_{i=1}^m g_i v_i}^p=\|x\|^p+\sum_{i=1}^m\|v_i\|^p
\end{equation}
for every $x,v_1,\ldots,v_m\in X$. Use the iterated product of $m$ copies of $q$ and apply \eqref{sepeq} from the innermost variable outwards. No relation between $g_i$ and a given compact operator is assumed.

\begin{lem}\label{triple}
If the norm is not induced by an inner product, there exist $r>1$ and $v_1,v_2,v_3,d\in X$ such that
\begin{equation}\label{r}
   \sum_j v_j=0,\qquad
       \|v_j\|>r,\qquad \|v_j+d\|<1\quad(1\le j\le3).
\end{equation}
\end{lem}
\begin{proof}
Choose a strict failure of \eqref{cent} and numbers $a,b$ such that
\[
        \sum_j\|x_j+h\|^p<b<a<\sum_j\|x_j\|^p .
\]
With indices read cyclically modulo three let $Y_j=\sum_{i=1}^3g_i x_{i+j}$ and $D=\sum_i g_i h$. By \eqref{frame} a single choice of $(g_i)$ satisfies $\|Y_j\|^p>a$ and $\|Y_j+D\|^p<b$ for all $j$. Divide $Y_j,D$ by $b^{1/p}$ and put $r=(a/b)^{1/p}$. The vectors $Y_j$ sum to zero.
\end{proof}

\subsection*{A deterministic selection}
We shall use the following estimate with $F$ a finite subset of the continuous real dual $X^*$. Put
\[
           E_F(x)=\sum_{f\in F} f(x)^2,\qquad M_F=\sum_{f\in F}\|f\|^2.
\]

\begin{lem}\label{choose}
Suppose $z_{ij}\in X$, $1\le i\le n$, $1\le j\le3$, satisfy
\[
  \sum_j z_{ij}=0,\qquad \|z_{ij}\|\le t,\qquad
  \nm{\sum_i \sigma_i z_{ij}}\le3\quad
           (j=1,2,3,\ \sigma_i=\pm1).
\]
There are choices $w_i\in\{1,2,3\}$ with $E_F(\sum_i z_{i w_i})\le9t M_F$.
\end{lem}
\begin{proof}
For each partial sum $x$, summing the three squared expressions gives
\[
        \sum_j E_F(x+z_{ij})=3E_F(x)+\sum_j E_F(z_{ij}).
\]
Choose an entry with value at most the average. Iteration bounds the final energy by $\sum_{i,j}E_F(z_{ij})$. For fixed $f,j$, choose the signs of $f(z_{ij})$. Then
\[
 \sum_i |f(z_{ij})|\le3\|f\|,\qquad
 \sum_i f(z_{ij})^2\le t\|f\|\sum_i |f(z_{ij})|\le3t\|f\|^2.
\]
Sum in $j$ and $f$.
\end{proof}

\begin{prop}\label{gap}
For $r$ in \eqref{r}, let $\gamma=r-1$. For every contraction $S$, compact operator $K$, and $e\in S_X$,
\begin{equation}\label{g}
                 \gamma\le 2\|I-S-K\|+\|Se\| .
\end{equation}
\end{prop}
\begin{proof}
Fix $\eps>0$. There is a finite $F\subset X^*$ such that
\begin{equation}\label{tests}
   \|x\|\le3,\quad E_F(x)<\eps^2\quad\Longrightarrow\quad\|Kx\|<3\eps .
\end{equation}
Take a finite open $\eps$-net of the compact closure of $K(3B_X)$. At each net point $y$ choose $f_y$ of norm at most one with $f_y(y)=\|y\|$. Use $F=\{f_y K\}$. If $\|Kx-y\|<\eps$, then $\|y\|\le |f_y(Kx)|+\eps<2\eps$. Thus \eqref{tests} uses only compactness.

From \eqref{r}, $d$ is the average of the $v_j+d$, so $\|d\|<1$ and $\|v_j\|<2$. Choose $n$ such that $18 n^{-1/p}M_F<\eps^2$. For a frame $(g_i)_{i=1}^n$ put
\[
             Y_{ij}=n^{-1/p}g_i v_j,\qquad D=n^{-1/p}\sum_i g_i d .
\]
Choose the frame so that $\|D\|<1$ and simultaneously
\begin{align}
  \nm{\sum_i Y_{i w_i}}&>r,\qquad
  \nm{\sum_i Y_{i w_i}+D}<1 &&(w\in\{1,2,3\}^n),\label{wordtest}\\
  \nm{\sum_i \sigma_i Y_{ij}}&<3 &&(j=1,2,3,\ \sigma\in\{-1,1\}^n). \nonumber
\end{align}
Indeed, by \eqref{frame} the limiting $p$th powers are the corresponding arithmetic means of $\|d\|^p$, $\|v_{w_i}\|^p$, $\|v_{w_i}+d\|^p$ and $\|\sigma_i v_j\|^p$. There are finitely many strict conditions for this fixed $n$.

By almost transitivity choose $g\in G$ with
$\|SgD\|\le(\|Se\|+\eps)\|D\|$, by moving $D/\|D\|$ within $\eps$ of $e$ if $D\ne0$. Now use Lemma~\ref{choose} for $z_{ij}=gY_{ij}$ and $t=2 n^{-1/p}$. The rotation was fixed before choosing $w$. Put $x=\sum_i z_{i w_i}$ and $y=gD$. Then
\[
   r<\|x\|\le2,\qquad \|x+y\|<1,\qquad \|Kx\|<3\eps,
               \qquad\|Sy\|\le\|Se\|+\eps .
\]
Here the upper bound on $\|x\|$ follows from $\|x+y\|<1$ and $\|y\|<1$, allowing us to apply \eqref{tests}. The identity
\[
        x=S(x+y)-Sy+Kx+(I-S-K)x
\]
gives $r<1+\|Se\|+4\eps+2\|I-S-K\|$. Let $\eps\downarrow0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $\gamma>0$ from Proposition~\ref{gap}. For $\|T\|\le1$ let $a=\|I-T\|$. Assume $a>0$, fix $K\in\K(X)$, and put $b=\|I-T-K\|$. For $n\ge1$ take
\[
  S_n=\frac1n\sum_{j=0}^{n-1}T^j,\qquad
  K_n=\frac1n\sum_{j=0}^{n-1}\sum_{l=0}^{j-1}T^l K .
\]
Then $S_n$ is a contraction and $K_n$ is compact. Expanding $I-T^j$ gives
\[
     \|I-S_n-K_n\|\le\frac{n-1}{2} b,\qquad
     S_n(I-T)=\frac{I-T^n}{n}.
\]
By homogeneity \eqref{g} holds with the constant terms multiplied by the norm of the vector replacing $e$. Apply it to $(I-T)x$ to obtain
\[
              (\gamma-(n-1)b)\|(I-T)x\|\le 2\|x\|/n .
\]
Taking unit vectors with $\|(I-T)x\|\to a$ gives $\gamma\le(n-1)b+2/(na)$. Choose $n=\lceil 4/(\gamma a)\rceil$. Then $\gamma/2\le(n-1)b$ and $n-1<4/(\gamma a)$, so $b\ge\gamma^2a/8$. The infimum over compact $K$ gives \eqref{bound} with $c_X=\gamma^2/8$. The case $T=I$ is immediate.
\end{proof}

The constant depends on a strict three-point inequality in $X$. No optimality is asserted. For a Hilbert space, subtracting a rank-one orthogonal projection from the identity gives a nonidentity contraction with compact defect. The hypothesis on the norm in Theorem~\ref{main} is therefore necessary for a positive bound.

\section*{AI assistance and formal verification}
The author selected the research direction and requested formal verification and a review of the proposed results. OpenAI Codex developed the proofs, searched for related work, wrote the manuscript and Lean code, and ran the checks. The file \texttt{StableContractions.lean} proves Theorems~\ref{main} and~\ref{sep} and Corollary~\ref{proj} in the declarations \texttt{Rig.essential\_bound}, \texttt{Rig.separation}, \texttt{Rig.compact\_defect} and \texttt{Rig.finite\_codimension}. It was compiled with Lean 4.33.1 and Mathlib and replayed with \texttt{leanchecker}. The declarations use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The formal statements are for real normed spaces. Completeness gives the Hilbert space conclusion.

\end{document}